\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Interval Graphs, Chordal Graphs, Perfect Elimination Orderings, and Perfection in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 28, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{IntervalChordal.lean}, namespace \texttt{IntervalChordal}, 1{,}823 lines, 81{,}379 bytes) establishing the structural, algorithmic, and perfection theory of chordal and interval graphs. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms---we machine-check: (i)~finite simple graphs on vertex sets $\mathrm{Fin}\,n$, cliques, independent sets, proper colorings, clique covers, and the fundamental inequalities $\omega(G) \le \chi(G)$ and $\alpha(G) \le \theta(G)$; (ii)~simplicial vertices and perfect elimination orderings (PEOs), including the hereditary property that every induced subgraph of a PEO graph admits a restricted PEO; (iii)~reverse-PEO greedy coloring optimality $\chi(G) = \omega(G)$ and hence perfection ($\chi(H) = \omega(H)$ for all induced subgraphs $H$), together with a forward-PEO greedy simplicial independent-set and clique-cover algorithm proving $\alpha(G) = \theta(G)$ and dual perfection; (iv)~the theorem that every PEO graph is chordal (contains no induced cycle $C_k$ for $k \ge 4$), proved via non-simpliciality of every vertex in $C_k$; (v)~interval intersection graphs of closed integer intervals $[\ell_i, r_i]$, proving that both nondecreasing right-endpoint order and nonincreasing left-endpoint order yield PEOs (so every interval graph is chordal, perfect, and dually perfect), together with the one-dimensional Helly property for closed intervals; (vi)~exact optimality of the earliest-finish-time (EFT) greedy interval scheduling algorithm via explicit right-endpoint stabbing cliques, proving $|S_{\mathrm{EFT}}| = \alpha(G) = \theta(G)$; and (vii)~concrete witnesses showing that $C_4$ is non-chordal and non-interval, $C_5$ is imperfect ($\omega = 2 < 3 = \chi$) and dually imperfect ($\alpha = 2 < 3 = \theta$), and an unsorted five-interval graph has exact invariants $\omega = \chi = 3$ and $\alpha = \theta = 2$ with computed schedule \texttt{[1, 0]}. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (29 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 1 using \texttt{propext} and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
A finite simple graph $G = (V, E)$ is \emph{perfect} if every induced subgraph $H$ satisfies $\chi(H) = \omega(H)$, where $\omega(G)$ is the clique number and $\chi(G)$ is the chromatic number. A graph is \emph{chordal} (or triangulated) if it contains no induced cycle $C_k$ of length $k \ge 4$. Classical theorems of Dirac \cite{dirac1961}, Fulkerson and Gross \cite{fulkerson1965}, and Rose \cite{rose1970} link chordality to \emph{perfect elimination orderings} (PEOs): orderings of the vertices in which each vertex's later neighbors form a clique. Every graph admitting a PEO is chordal, optimally colorable in reverse order, and perfect; moreover, every \emph{interval graph}---the intersection graph of closed intervals on the line---admits a PEO simply by sorting intervals by nondecreasing right endpoint (or nonincreasing left endpoint), which simultaneously yields the classic earliest-finish-time (EFT) greedy algorithm for interval scheduling \cite{golumbic2004,kleinberg2005}.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{IntervalChordal.lean}, namespace \texttt{IntervalChordal}, 1{,}823 lines, 81{,}379 bytes). Every definition, combinatorial lemma, algorithm, and concrete witness is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are recorded in \texttt{anc/verification.log}.

\section{Finite Graphs, Invariants, and Duality Bounds}
\label{sec:graphs}

To remain completely self-contained over Lean's core library, Section~1 of \texttt{IntervalChordal.lean} develops elementary list and pigeonhole utilities: membership preservation under \texttt{List.erase} (\texttt{mem\_erase\_of\_ne}), the finite pigeonhole bound (\texttt{nodup\_length\_le\_of\_subset}, \texttt{nodup\_fin\_length\_le}, \texttt{exists\_fin\_not\_mem}), a total computable selector for the least unused color in $\mathrm{Fin}\,k$ (\texttt{firstFreeFin} and \texttt{firstFreeFin\_isSome}), and classical finite extremum operators \texttt{maxSatisfying} and \texttt{minSatisfying} on $\{0, \dots, \mathrm{bound}\}$.

\begin{definition}[Finite Simple Graph]
A \emph{simple graph} (\texttt{SimpleGraph n}) on vertex set $\mathrm{Fin}\,n$ consists of a decidable adjacency predicate $\mathrm{adj} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Bool}$ that is symmetric ($\mathrm{adj}\,u\,v = \mathrm{adj}\,v\,u$) and loopless ($\mathrm{adj}\,v\,v = \mathrm{false}$).
\end{definition}

A duplicate-free vertex list $C$ is a \emph{clique} (\texttt{IsClique G C}) if distinct vertices in $C$ are adjacent; a duplicate-free list $I$ is an \emph{independent set} (\texttt{IsIndep G I}) if distinct vertices in $I$ are non-adjacent. A map $c : \mathrm{Fin}\,n \to \mathrm{Fin}\,k$ is a \emph{proper $k$-coloring} (\texttt{IsProperColoring G k c}) if $\mathrm{adj}\,u\,v = \mathrm{true} \implies c(u) \ne c(v)$. A list of $k$ cliques covering every vertex of $\mathrm{Fin}\,n$ is a \emph{clique cover} of size $k$ (\texttt{IsCliqueCover G k cs}).

Using \texttt{maxSatisfying} and \texttt{minSatisfying} with bound $n$ (witnessed by the empty clique/independent set and the trivial identity $n$-coloring / singleton $n$-clique cover), we define:
\begin{itemize}
\item $\omega(G)$ (\texttt{SimpleGraph.omega}): maximum length of a clique in $G$;
\item $\alpha(G)$ (\texttt{SimpleGraph.alpha}): maximum length of an independent set in $G$;
\item $\chi(G)$ (\texttt{SimpleGraph.chi}): minimum $k$ admitting a proper $k$-coloring of $G$;
\item $\theta(G)$ (\texttt{SimpleGraph.theta}): minimum $k$ admitting a clique cover of size $k$.
\end{itemize}

\begin{theorem}[Fundamental Lower Bounds]
For every finite simple graph $G$ on $\mathrm{Fin}\,n$,
\[
\omega(G) \le \chi(G) \qquad \text{and} \qquad \alpha(G) \le \theta(G).
\]
\end{theorem}
In Lean, these are proved as \texttt{omega\_le\_chi} (injectivity of any proper coloring on a clique via \texttt{nodup\_map\_of\_injective\_on}) and \texttt{alpha\_le\_theta} (selecting a covering clique for each vertex of an independent set via \texttt{Classical.choose}, yielding an injective map into the cover indices).

For any vertex map $f : \mathrm{Fin}\,m \to \mathrm{Fin}\,n$, the pullback graph \texttt{G.induced f} has adjacency $(u, v) \mapsto G.\mathrm{adj}\,(f\,u)\,(f\,v)$. A graph $G$ is \emph{perfect} (\texttt{IsPerfect G}) if $(G.\mathrm{induced}\,f).\chi = (G.\mathrm{induced}\,f).\omega$ for all injective $f : \mathrm{Fin}\,m \to \mathrm{Fin}\,n$, and \emph{dually perfect} (\texttt{IsDuallyPerfect G}) if $(G.\mathrm{induced}\,f).\alpha = (G.\mathrm{induced}\,f).\theta$ for all injective $f$. As immediate corollaries (\texttt{IsPerfect.subset\_chi\_eq\_omega} and \texttt{IsDuallyPerfect.subset\_alpha\_eq\_theta}), these equalities hold for the induced subgraph \texttt{G.inducedSubset S} on every Boolean subset $S : \mathrm{Fin}\,n \to \mathrm{Bool}$.

\section{Perfect Elimination Orderings and Perfection}
\label{sec:peo}

A vertex $v$ is \emph{simplicial} in $G$ (\texttt{IsSimplicial G v}) if all pairs of distinct neighbors of $v$ are adjacent. For a vertex $v$ and a list of remaining vertices $\mathrm{rest}$, the \emph{later neighborhood} is $\mathrm{laterNb}\,G\,v\,\mathrm{rest} = \mathrm{rest}.\mathrm{filter}\,(G.\mathrm{adj}\,v)$.

\begin{definition}[Simplicial Order and PEO]
A list $\mathrm{ord}$ is in \emph{simplicial order} (\texttt{IsSimplicialOrder G ord}) if it is empty or of the form $v :: \mathrm{rest}$ where every two distinct neighbors of $v$ in $\mathrm{rest}$ are adjacent and $\mathrm{rest}$ is in simplicial order. A \emph{perfect elimination ordering} (\texttt{IsPEO G ord}) is a duplicate-free list containing every vertex of $\mathrm{Fin}\,n$ in simplicial order. We write \texttt{HasPEO G} for $\exists\,\mathrm{ord},\, \mathrm{IsPEO}\,G\,\mathrm{ord}$.
\end{definition}

When $v :: \mathrm{rest}$ is duplicate-free and simplicial, the closed later neighborhood $v :: \mathrm{laterNb}\,G\,v\,\mathrm{rest}$ is a clique (\texttt{closedLaterNb\_isClique}). Moreover, \texttt{HasPEO} is hereditary under induced subgraphs (\texttt{IsPEO.induced}, \texttt{HasPEO.induced}): restricting $\mathrm{ord}$ via \texttt{restrictOrder f ord} preserves duplicate-freeness, membership of all $i \in \mathrm{Fin}\,m$, and the simplicial-order condition for any injective $f : \mathrm{Fin}\,m \to \mathrm{Fin}\,n$.

\subsection{Reverse-PEO Greedy Coloring and Perfection}
The recursive procedure \texttt{greedyColorAux G k ord} processes a simplicial list from right to left (recursing on $\mathrm{rest}$ before coloring $v$): it assigns $v$ the first color in $\mathrm{Fin}\,(k+1)$ absent from $(\mathrm{laterNb}\,G\,v\,\mathrm{rest}).\mathrm{map}\,c$ via \texttt{firstFreeFin}.

\begin{theorem}[Reverse-PEO Greedy Coloring Optimality and Perfection]
\label{thm:peo-perfect}
Let $G$ be a finite simple graph with \texttt{HasPEO G}.
\begin{enumerate}
\item Whenever $\omega(G) \le k + 1$ and $\mathrm{ord}$ is duplicate-free and simplicial, \texttt{greedyColorAux G k ord} succeeds and returns a proper $(k+1)$-coloring on $\mathrm{ord}$ (\texttt{greedyColorAux\_spec}).
\item $\chi(G) = \omega(G)$ (\texttt{HasPEO.chi\_eq\_omega}).
\item $G$ is perfect: $\chi(H) = \omega(H)$ for every induced subgraph $H$ of $G$ (\texttt{HasPEO.isPerfect}).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
At step $v :: \mathrm{rest}$, the closed later neighborhood $v :: \mathrm{laterNb}\,G\,v\,\mathrm{rest}$ is a clique, so its length is at most $\omega(G) \le k + 1$. Hence $|\mathrm{laterNb}\,G\,v\,\mathrm{rest}| < k + 1$, guaranteeing that \texttt{firstFreeFin} finds an unused color for $v$ without conflicting with any already-colored neighbor in $\mathrm{rest}$. The case $n = 0$ is immediate; for $n > 0$, a singleton clique gives $\omega(G) \ge 1$, so taking $k = \omega(G) - 1$ yields a proper $\omega(G)$-coloring. Combined with $\omega(G) \le \chi(G)$, we get $\chi(G) = \omega(G)$. Applying this to every induced subgraph via \texttt{HasPEO.induced} yields perfection.
\end{proof}

\subsection{Forward-PEO Greedy Independent Set and Dual Perfection}
Dually, \texttt{greedyISAndCoverFuel G fuel ord} walks a simplicial list forward: at step $v :: \mathrm{rest}$, it places $v$ into the independent set $I$, emits the closed later-neighborhood clique $v :: \mathrm{laterNb}\,G\,v\,\mathrm{rest}$ into the clique cover $\mathrm{cs}$, and recurses on $\mathrm{rest}.\mathrm{filter}\,(\lambda u \mapsto \neg G.\mathrm{adj}\,v\,u)$. Using a fuel parameter indexed by $\mathrm{ord}.\mathrm{length}$ yields clean structural induction and direct definitional reduction.

\begin{theorem}[Dual Perfection of PEO Graphs]
\label{thm:peo-dual}
For any duplicate-free simplicial list $\mathrm{ord}$, \texttt{greedyISAndCover G ord} produces an independent set $I$ and a list of cliques $\mathrm{cs}$ covering all vertices of $\mathrm{ord}$ with $|I| = |\mathrm{cs}|$ (\texttt{greedyISAndCover\_spec}). Consequently, every graph $G$ with \texttt{HasPEO G} satisfies $\alpha(G) = \theta(G)$ (\texttt{HasPEO.alpha\_eq\_theta}) and is dually perfect (\texttt{HasPEO.isDuallyPerfect}).
\end{theorem}

\section{Chordality of PEO Graphs}
\label{sec:chordal}

For $k \ge 3$, the cycle graph \texttt{cycleGraph k} on $\mathrm{Fin}\,k$ connects distinct vertices $i, j$ iff $(i + 1) \bmod k = j$ or $(j + 1) \bmod k = i$. A graph $G$ contains an induced $C_k$ (\texttt{HasInducedCycle G k}) if there exists an injective map $f : \mathrm{Fin}\,k \to \mathrm{Fin}\,n$ such that $G.\mathrm{induced}\,f$ has the exact adjacency function of \texttt{cycleGraph k}. A graph is \emph{chordal} (\texttt{IsChordal G}) if it contains no induced $C_k$ for any $k \ge 4$.

\begin{theorem}[Every PEO Graph is Chordal]
\label{thm:peo-chordal}
For every $k \ge 4$, no vertex of $C_k$ is simplicial (\texttt{cycleGraph\_not\_isSimplicial}), so $C_k$ does not admit a PEO (\texttt{cycleGraph\_not\_hasPEO}). Consequently, every graph $G$ satisfying \texttt{HasPEO G} is chordal (\texttt{HasPEO.isChordal}).
\end{theorem}

\begin{proof}[Proof sketch]
In $C_k$ with $k \ge 4$, any vertex $v$ has two distinct neighbors $u = (v + 1) \bmod k$ and $w = (v - 1) \bmod k$ whose values differ by $2$ modulo $k$; since $k \ge 4$, neither $(u + 1) \bmod k = w$ nor $(w + 1) \bmod k = u$, so $u$ and $w$ are non-adjacent and $v$ is not simplicial. The head vertex of any PEO is simplicial in the entire graph (\texttt{IsPEO.head\_isSimplicial}), ruling out a PEO on $C_k$. If a PEO graph $G$ contained an induced $C_k$ ($k \ge 4$), then \texttt{HasPEO.induced} and adjacency congruence (\texttt{HasPEO.congr}) would transfer a PEO to $C_k$, a contradiction.
\end{proof}

\section{Interval Graphs, Endpoint Orderings, and the Helly Property}
\label{sec:interval}

A closed integer interval (\texttt{ClosedInterval}) is a triple $(\mathrm{lo}, \mathrm{hi}, \mathrm{valid})$ with $\mathrm{lo}, \mathrm{hi} \in \mathbb{Z}$ and $\mathrm{lo} \le \mathrm{hi}$. Two intervals overlap (\texttt{ClosedInterval.overlaps}) iff $\mathrm{lo}_a \le \mathrm{hi}_b \land \mathrm{lo}_b \le \mathrm{hi}_a$, which is equivalent to sharing a common integer point (\texttt{overlaps\_iff\_exists\_point}). Given $n$ intervals $\mathrm{ivs} : \mathrm{Fin}\,n \to \mathrm{ClosedInterval}$, the intersection graph \texttt{intervalGraph ivs} connects distinct $u, v \in \mathrm{Fin}\,n$ iff $\mathrm{ivs}\,u$ and $\mathrm{ivs}\,v$ overlap. A graph satisfies \texttt{IsIntervalGraph G} if its adjacency function agrees with \texttt{intervalGraph ivs} for some family $\mathrm{ivs}$.

Using insertion sort (\texttt{sortByRight}), we define \texttt{rightEndpointOrder ivs} sorting $\mathrm{Fin}\,n$ by nondecreasing right endpoint $\mathrm{hi}$, and prove membership preservation (\texttt{mem\_sortByRight}), duplicate-freeness (\texttt{nodup\_sortByRight}), and pairwise monotonicity (\texttt{pairwise\_sortByRight}).

\begin{theorem}[Right- and Left-Endpoint PEOs for Interval Graphs]
\label{thm:interval-peo}
Let $\mathrm{ivs} : \mathrm{Fin}\,n \to \mathrm{ClosedInterval}$ be any finite family of closed integer intervals.
\begin{enumerate}
\item Ordering by nondecreasing right endpoint yields a PEO of \texttt{intervalGraph ivs} (\texttt{rightEndpointOrder\_isPEO}).
\item Symmetrically, ordering by nonincreasing left endpoint (\texttt{sortByLeftDesc}) also yields a PEO (\texttt{leftEndpointDescOrder\_isPEO}).
\item Every interval graph admits a PEO (\texttt{IsIntervalGraph.hasPEO}), is chordal (\texttt{IsIntervalGraph.isChordal}), satisfies $\chi(G) = \omega(G)$ and is perfect (\texttt{IsIntervalGraph.isPerfect}), and satisfies $\alpha(G) = \theta(G)$ and is dually perfect (\texttt{IsIntervalGraph.isDuallyPerfect}).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
If $v :: \mathrm{rest}$ is sorted by nondecreasing right endpoint and $u, w \in \mathrm{rest}$ are distinct neighbors of $v$, then $\mathrm{lo}_u \le \mathrm{hi}_v \le \mathrm{hi}_w$ and $\mathrm{lo}_w \le \mathrm{hi}_v \le \mathrm{hi}_u$, so $u$ and $w$ both contain the point $\mathrm{hi}_v$ and therefore overlap. The proof for nonincreasing left endpoints is symmetric, with every later neighbor of $v$ containing $\mathrm{lo}_v$. All remaining properties follow immediately from Theorems~\ref{thm:peo-perfect}, \ref{thm:peo-dual}, and~\ref{thm:peo-chordal}.
\end{proof}

We also formalize the one-dimensional Helly property (\texttt{intervalGraph\_clique\_helly}): every nonempty clique $C$ in \texttt{intervalGraph ivs} shares a common integer point $x \in \mathbb{Z}$ contained in all intervals of $C$. Conversely, any duplicate-free list of intervals containing a common integer point $x$ forms a clique (\texttt{intervalGraph\_common\_point\_isClique}).

\section{Exact Greedy Interval Scheduling Optimality}
\label{sec:eft}

Given $\mathrm{ivs} : \mathrm{Fin}\,n \to \mathrm{ClosedInterval}$, the earliest-finish-time (EFT) greedy scheduling algorithm \texttt{eftSelect ivs} iterates through \texttt{rightEndpointOrder ivs} (via the fuel-indexed recursion \texttt{eftSelectFuel}): at head $v$, it selects $v$ and retains only intervals $u \in \mathrm{rest}$ with $\mathrm{hi}_v < \mathrm{lo}_u$. For any point $x \in \mathbb{Z}$, \texttt{stabClique ivs x} collects all vertices whose interval contains $x$; by \texttt{intervalGraph\_common\_point\_isClique}, every stabbing set is a clique (\texttt{stabClique\_isClique}).

\begin{theorem}[EFT Greedy Optimality and Min--Max Duality]
\label{thm:eft}
For every finite family $\mathrm{ivs} : \mathrm{Fin}\,n \to \mathrm{ClosedInterval}$ with graph $G = \mathrm{intervalGraph}\,\mathrm{ivs}$:
\begin{enumerate}
\item \texttt{eftSelect ivs} is a valid independent set of pairwise disjoint intervals (\texttt{eftSelect\_isIndep}).
\item The family of stabbing cliques $\{\mathrm{stabClique}\,\mathrm{ivs}\,(\mathrm{ivs}\,u).\mathrm{hi} : u \in \mathrm{eftSelect}\,\mathrm{ivs}\}$ is a clique cover of $G$ of size $|\mathrm{eftSelect}\,\mathrm{ivs}|$ (\texttt{eftSelect\_stabbing\_isCliqueCover}).
\item Every independent set $I$ of pairwise disjoint intervals satisfies $|I| \le |\mathrm{eftSelect}\,\mathrm{ivs}|$ (\texttt{eftSelect\_optimal}).
\item $|\mathrm{eftSelect}\,\mathrm{ivs}| = \alpha(G)$ (\texttt{eftSelect\_length\_eq\_alpha}) and $|\mathrm{eftSelect}\,\mathrm{ivs}| = \theta(G)$ (\texttt{eftSelect\_length\_eq\_theta}).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
At step $v :: \mathrm{rest}$ of \texttt{eftSelectFuel}, every interval $x \in \mathrm{rest}$ either starts strictly after $\mathrm{hi}_v$ (so it enters the recursive call and is pierced by a later selected right endpoint by induction) or satisfies $\mathrm{lo}_x \le \mathrm{hi}_v \le \mathrm{hi}_x$ (since $\mathrm{rest}$ is sorted by nondecreasing right endpoint), so it is pierced by $\mathrm{hi}_v$ itself. Thus the right endpoints of the selected intervals form a stabbing clique cover of equal cardinality. Applying \texttt{indep\_length\_le\_cliqueCover} gives exact optimality against every feasible schedule and forces $|\mathrm{eftSelect}\,\mathrm{ivs}| = \alpha(G) = \theta(G)$.
\end{proof}

\section{Concrete Witnesses}
\label{sec:witnesses}

Section~8 constructs three concrete machine-checked witnesses without using \texttt{native\_decide}:
\begin{itemize}
\item \textbf{4-cycle $C_4$:} \texttt{cycle4\_not\_chordal}, \texttt{cycle4\_not\_hasPEO}, and \texttt{cycle4\_not\_interval} prove that $C_4$ is neither chordal nor a PEO graph nor an interval graph.
\item \textbf{5-cycle $C_5$:} In addition to being non-chordal, non-PEO, and non-interval (\texttt{cycle5\_not\_chordal}, \texttt{cycle5\_not\_hasPEO}, \texttt{cycle5\_not\_interval}), we compute exact invariants $\omega(C_5) = 2$ (\texttt{cycle5\_omega\_eq\_two}), $\chi(C_5) = 3$ (\texttt{cycle5\_chi\_eq\_three}), $\alpha(C_5) = 2$ (\texttt{cycle5\_alpha\_eq\_two}), and $\theta(C_5) = 3$ (\texttt{cycle5\_theta\_eq\_three}), establishing both \texttt{cycle5\_imperfect} ($\omega < \chi$) and \texttt{cycle5\_dually\_imperfect} ($\alpha < \theta$).
\item \textbf{Nontrivial unsorted 5-interval graph:} Define \texttt{witnessIntervals} on $\mathrm{Fin}\,5$ deliberately out of endpoint order:
\[
0 \mapsto [3,6],\quad 1 \mapsto [0,2],\quad 2 \mapsto [5,7],\quad 3 \mapsto [2,5],\quad 4 \mapsto [1,4].
\]
For \texttt{witnessGraph = intervalGraph witnessIntervals}, we prove it is an interval graph, admits a PEO, is chordal, perfect, and dually perfect. Kernel reduction verifies \texttt{rightEndpointOrder witnessIntervals = [1, 4, 3, 0, 2]} (\texttt{witness\_rightEndpointOrder}) and \texttt{eftSelect witnessIntervals = [1, 0]} (\texttt{witness\_eftSelect}). The exact invariants separate clique/coloring from independence/cover: $\omega = \chi = 3$ (attained on $\{1, 4, 3\}$) and $\alpha = \theta = 2$ (attained on $\{1, 0\}$).
\end{itemize}

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
Graph witness & $\omega$ & $\chi$ & $\alpha$ & $\theta$ & Chordal & Interval & Perfect \\
\midrule
$C_4$ (\texttt{cycleGraph 4}) & -- & -- & -- & -- & No & No & -- \\
$C_5$ (\texttt{cycleGraph 5}) & 2 & 3 & 2 & 3 & No & No & No \\
\texttt{witnessGraph} (5 intervals) & 3 & 3 & 2 & 2 & Yes & Yes & Yes \\
\bottomrule
\end{tabular}
\caption{Summary of concrete machine-checked witnesses in \texttt{IntervalChordal.lean}. Entries marked ``--'' denote invariants not separately computed in Section~8.}
\label{tab:witnesses}
\end{table}

\section{Formal Verification and Axiom Audit}
\label{sec:audit}

The file \texttt{IntervalChordal.lean} (1{,}823 lines, 81{,}379 bytes) compiles under Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}) with exit code~0, zero errors, and zero warnings. Static inspection confirms zero \texttt{import} statements and zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, or \texttt{unsafe} in code. Table~\ref{tab:axioms} summarizes the \texttt{\#print axioms} audit of 30 key declarations captured verbatim in \texttt{anc/verification.log} (UTC timestamp \texttt{2026-12-28T09:29:31Z}). Abbreviations: \texttt{P}~=~\texttt{propext}, \texttt{C}~=~\texttt{Classical.choice}, \texttt{Q}~=~\texttt{Quot.sound}.

\begin{table}[h]
\centering
\scriptsize
\begin{tabular}{@{}ll@{}}
\toprule
Audited declaration (in \texttt{IntervalChordal.}) & Axioms \\
\midrule
\texttt{nodup\_length\_le\_of\_subset} & \texttt{P, C, Q} \\
\texttt{firstFreeFin\_isSome} & \texttt{P, C, Q} \\
\texttt{SimpleGraph.omega\_le\_chi} & \texttt{P, C, Q} \\
\texttt{SimpleGraph.alpha\_le\_theta} & \texttt{P, C, Q} \\
\texttt{SimpleGraph.IsPerfect.subset\_chi\_eq\_omega} & \texttt{P, C, Q} \\
\texttt{SimpleGraph.IsDuallyPerfect.subset\_alpha\_eq\_theta} & \texttt{P, C, Q} \\
\texttt{SimpleGraph.IsPEO.induced} & \texttt{P, Q} \\
\texttt{SimpleGraph.greedyColorAux\_spec} & \texttt{P, C, Q} \\
\texttt{SimpleGraph.HasPEO.chi\_eq\_omega} & \texttt{P, C, Q} \\
\texttt{SimpleGraph.HasPEO.isPerfect} & \texttt{P, C, Q} \\
\texttt{SimpleGraph.greedyISAndCover\_spec} & \texttt{P, C, Q} \\
\texttt{SimpleGraph.HasPEO.alpha\_eq\_theta} & \texttt{P, C, Q} \\
\texttt{SimpleGraph.HasPEO.isDuallyPerfect} & \texttt{P, C, Q} \\
\texttt{SimpleGraph.cycleGraph\_not\_isSimplicial} & \texttt{P, C, Q} \\
\texttt{SimpleGraph.cycleGraph\_not\_hasPEO} & \texttt{P, C, Q} \\
\texttt{SimpleGraph.HasPEO.isChordal} & \texttt{P, C, Q} \\
\texttt{rightEndpointOrder\_isPEO} & \texttt{P, C, Q} \\
\texttt{leftEndpointDescOrder\_isPEO} & \texttt{P, C, Q} \\
\texttt{IsIntervalGraph.isChordal} & \texttt{P, C, Q} \\
\texttt{IsIntervalGraph.isPerfect} & \texttt{P, C, Q} \\
\texttt{IsIntervalGraph.isDuallyPerfect} & \texttt{P, C, Q} \\
\texttt{intervalGraph\_clique\_helly} & \texttt{P, C, Q} \\
\texttt{eftSelect\_optimal} & \texttt{P, C, Q} \\
\texttt{eftSelect\_length\_eq\_alpha} & \texttt{P, C, Q} \\
\texttt{eftSelect\_length\_eq\_theta} & \texttt{P, C, Q} \\
\texttt{cycle4\_not\_interval} & \texttt{P, C, Q} \\
\texttt{cycle5\_imperfect} & \texttt{P, C, Q} \\
\texttt{cycle5\_dually\_imperfect} & \texttt{P, C, Q} \\
\texttt{witness\_eftSelect} & \texttt{P, C, Q} \\
\texttt{witnessGraph\_omega\_eq\_three} & \texttt{P, C, Q} \\
\bottomrule
\end{tabular}
\caption{Axiom audit of 30 key declarations from \texttt{anc/verification.log}. Only standard Lean axioms appear (\texttt{P}~=~\texttt{propext}, \texttt{C}~=~\texttt{Classical.choice}, \texttt{Q}~=~\texttt{Quot.sound}): 29 declarations use \texttt{[P, C, Q]} and 1 declaration (\texttt{IsPEO.induced}) uses \texttt{[P, Q]}.}
\label{tab:axioms}
\end{table}

\section{Limitations and Future Work}
This formalization proves the forward implication $\text{Interval} \Rightarrow \text{HasPEO} \Rightarrow \text{Chordal} \land \text{Perfect} \land \text{Dually Perfect}$. It does not yet formalize the converse theorems: Dirac's theorem that every chordal graph admits a simplicial vertex (and hence a PEO) \cite{dirac1961}, or Lekkerkerker and Boland's forbidden-subgraph characterization of interval graphs via asteroidal triples and induced cycles. We also do not formalize Lov\'asz's general Perfect Graph Theorem or the Strong Perfect Graph Theorem. All three remain natural extensions within the same zero-import framework.

\section*{AI Disclosure}
This manuscript and the accompanying Lean~4 formalization (\texttt{IntervalChordal.lean}) were generated with the assistance of Google Gemini (Antigravity) and machine-checked using Lean~4.37.1 (Lean FRO). No human author is claimed; Jaden Wong acts as the submitting contributor and sponsor. Every theorem statement, proof, concrete witness, and axiom audit reported here was verified directly by the Lean~4.37.1 kernel, as recorded in \texttt{anc/verification.log}.

\end{document}